\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,needspace,booktabs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={A Brownian sheet for sifted integers in arithmetic progressions and short intervals},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\Needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{\detokenize{#1}}}}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\ov}{\overline}
\newcommand{\wh}{\widehat}
\newcommand{\E}{\mathbb E}

\newcommand{\vph}{\varphi}

\newcommand{\e}{\mathrm e}
\newcommand{\supp}{\operatorname{supp}}

\makeatletter
\renewcommand*\l@section{\vskip2.8pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother

\newcommand{\Prob}{\mathbb P}

\begin{document}
\begin{center}
{\LARGE\bfseries A Brownian sheet for sifted integers\\[4pt]in arithmetic progressions and short intervals\par}
\vspace{11pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Let $X$ be a large integer. Choose a reduced residue $a$ uniformly
modulo $X$, and count the integers among the first $ht$ terms of
$a,a+X,\ldots$ which have no prime factor up to $h^v$. We prove
a functional limit theorem in the two variables $t$ and $v$.
Under the generalized Riemann hypothesis for Dirichlet $L$-functions
it applies, for instance, with $h=\lfloor\exp((\log X)^\alpha)\rfloor$
for any fixed $0<\alpha<1$. After centering and division by the
sieve density, a common normalization gives a Brownian sheet at
\[
           \big(t,\,v\Prob(Z>1/v)\big),
\]
where $Z$ has the Dickman distribution. We also give the limit when
the prime factors of the modulus affect the covariance.

For short intervals with starting point uniform on $[X,2X]$ we
obtain the same limit under the Riemann hypothesis, using a local
mean. Both conclusions hold unconditionally in a shorter range.
We approximate the sieve by a short divisor sum in mean square,
uniformly as the cutoff passes individual primes. This leaves
a periodic problem. The limit persists on almost all blocks of
starting points as soon as the block length dominates both $h$
and the mean spacing of admissible starts.
\end{abstract}
\tableofcontents
\clearpage
\section{Two ways to count sifted integers}\label{sec:start}

How do the fluctuations of a count change when we sieve a little
further? Consider first a complete period of a sieve. At each new
prime $p$ we remove a random residue class, independently of the
classes already removed. Dividing by $1-1/p$ preserves conditional
expectations. Hence, after dividing the count by its sieve density,
the covariance between two sieving levels is determined entirely at
the lower level.

For actual intervals the complete period can be much longer than
the range of the starting point. For example, take
$h=\lfloor\exp((\log X)^{3/4})\rfloor$ and sieve up to $h$.
The product of the sieving primes has logarithm asymptotic to $h$,
whereas we take the starting point in a sample of length only $X$.
Even the choice of a mean matters in this comparison. We give
two arithmetic settings in which the full covariance calculation,
and a Gaussian limit with it, can be recovered.

\subsect{The counts}
Let $X\to\infty$ and let $h=h(X)$ be a positive integer. Write
\begin{equation}\label{eq:size}
 L=\log X,\qquad h\to\infty,\qquad s=\frac L{\log h}\to\infty,
                  \qquad \log L=o(s\log s).
\end{equation}
Fix $0<a<b<\infty$. Use $0\le t\le1$ for length and
$a\le v\le b$ for the sieve. Put
\[
 A_y(n)=\ind_{\text{all prime factors of }n\text{ exceed }y},
 \qquad
 \Delta_v=\prod_{\substack{p\le h^v\\p\nmid q}}(1-1/p).
\]
Thus $A_y(1)=1$. We use the following two probability spaces.
\begin{itemize}
\item In the progression problem, $q=X$ is an integer and $r$
is drawn uniformly from $1\le r\le q$ with $(r,q)=1$. Put
\begin{equation}\label{eq:ap}
   S_j(v)=\sum_{0\le i<j} A_{h^v}(r+iq),\qquad
   Y_j(v)=S_j(v)-\E S_j(v).
\end{equation}
In particular the mean is the exact sum over $n\le jq$ coprime
to $q$, divided by $\vph(q)$.
\item In the interval problem, $q=1$ and $x$ is uniform on $[X,2X]$.
With $N=\lfloor X^{1/4}\rfloor$, put
\begin{equation}\label{eq:vertical}
   S_j(v)=\sum_{x<n\le x+j} A_{h^v}(n),\qquad
   Y_j(v)=S_j(v)-(j/N)S_N(v).
\end{equation}
The mean per position is measured on a longer interval with
the same starting point.
\end{itemize}
We normalize at the nodes by
\begin{equation}\label{eq:process}
             D_X(j/h,v)=\sqrt{\frac{\Delta_1}h}\,
                              \frac{Y_j(v)}{\Delta_v}.
\end{equation}
Interpolate linearly in each coordinate on the grid with first
coordinates $j/h$ for $0\le j\le h$ and second coordinates $a,b$
and the intervening values $\log p/\log h$ for $p\nmid q$.
We use the uniform norm on the continuous functions on the resulting
rectangle. Write $B(t,u)$ for a standard Brownian sheet on the
positive quadrant, with continuous paths and covariance
$(t\wedge t')(u\wedge u')$. Write $Z$ for a Dickman random variable,
specified by
\[
        \E\exp(zZ)=\exp\left(\int_0^1\frac{\exp(zu)-1}{u}\dd u\right).
\]

\begin{thm}\label{thm:main}
Assume \eqref{eq:size}. In \eqref{eq:ap} assume the generalized
Riemann hypothesis for Dirichlet $L$-functions and
\begin{equation}\label{eq:omission}
       \sum_{\substack{p\mid q\\p\le h^{\max(b,1)}}}
                 \frac{\log p}{p}=o(\log h).
\end{equation}
In \eqref{eq:vertical} assume the Riemann hypothesis for $\zeta$.
Then in either experiment
\begin{equation}\label{eq:dick}
       D_X\ \Longrightarrow\ B(t,\tau(v)),\qquad
                 \tau(v)=v\Prob(Z>1/v).
\end{equation}
The second moments of the uniform norms converge. At every
fixed $v\in[a,b]$,
\begin{equation}\label{eq:var}
           \E Y_h(v)^2\sim h\Delta_v\Prob(Z>1/v).
\end{equation}
The uniform distance between the step functions and the
interpolants tends to zero in mean square.
In both problems the hypothesis on zeros may be dropped if
\begin{equation}\label{eq:elementary}
                       \log h=o(s\log s).
\end{equation}
\end{thm}

For $h=\lfloor\exp(L^\alpha)\rfloor$ with $0<\alpha<1$
the conditions \eqref{eq:size} and \eqref{eq:omission} hold for
every modulus. Indeed the full sum of $(\log p)/p$ over $p\mid q$
is $O(1+\log L)$ by splitting at $L$. Condition
\eqref{eq:elementary} holds up to and including $\alpha=1/2$.
The Dickman density is $\exp(-\gamma)$ on $(0,1)$, where $\gamma$
is Euler's constant. In particular
\[
                   \tau(v)=v-\exp(-\gamma)\quad (v\ge1).
\]
At lengths $h$ and thresholds $h$ and $h^2$, the two values
of $D_X$ therefore have limiting covariance $1-\exp(-\gamma)$
and the increment between them has limiting variance one.
This distinguishes a change of threshold from a change of length.

\subsect{Moduli containing many small primes}
Set $b_*=\max(b,1)$. For $z_p=\log p/\log h$, define
\begin{equation}\label{eq:measure}
            \nu_X=\sum_{\substack{z_p\le b_*\\p\nmid q}}
                           \frac{z_p}{p}\,\delta_{z_p}.
\end{equation}
Any sequence has a subsequence on which $\nu_X$ converges weakly
on $[0,b_*]$. By Mertens' estimates every limit $\nu$ satisfies
$0\le\dd\nu(u)\le\dd u$. For such a limit put
\begin{align}
  R(v)&=\exp\left(\int_1^v\frac{\dd\nu(u)}u\right),
       &\E\exp(zZ_v)&=\exp\left(\int_0^v
                          (\exp(zu)-1)\frac{\dd\nu(u)}u\right).
                                                       \label{eq:clock}
\end{align}
The first integral is oriented. The second transform is that of
the sum of the points up to $v$ of a Poisson process with intensity
$\dd\nu(u)/u$. The sum is finite almost surely since its mean is
$\nu([0,v])$.

\begin{thm}\label{thm:general}
Under the assumptions for progressions in Theorem~\ref{thm:main},
replace \eqref{eq:omission} by $\nu_X\to\nu$ weakly. All conclusions
hold with
\[
          \tau(v)=R(v)\Prob(Z_v>1),\qquad
          \frac{\E Y_h(v)^2}{h\Delta_v}\longrightarrow\Prob(Z_v>1)
\]
in place of the time in \eqref{eq:dick} and the equivalent
in \eqref{eq:var}. A zero limit is allowed.
\end{thm}

For example, let $q$ be the product of the primes up to $w\to\infty$
and take $h=\lfloor w^{1/c}\rfloor$ for fixed $c>0$.
Here $\dd\nu(u)=\ind_{u>c}\dd u$ on $[0,b_*]$.
For $v<c$ the count in each class is exactly $j$ for all large
$w$. Under \eqref{eq:omission}, or in the interval problem,
$\dd\nu(u)=\dd u$, $R(v)=v$ and $Z_v$ has law $vZ$.
Theorem~\ref{thm:general} thus includes the progression part of
Theorem~\ref{thm:main}.

These statements sample a reduced class for each given modulus.
They give no maximum over classes, and $h^v=X^{o(1)}$ leaves a
sifted set much larger than the primes in the usual range
\eqref{eq:omission}. We next describe the
length needed to see the same law in a shorter sample.

\subsect{Local distributions}
In progressions write $\varrho=\vph(q)/q$, and for intervals
put $\varrho=1$. Fix any partition of the representatives $1,\ldots,q$
or the domain $[X,2X]$ into consecutive blocks of lengths between
$B_0/2$ and $2B_0$. The partition may depend on $X$.
Sample uniformly within one block, retaining
the coprimality requirement for progressions. Say that a limit
holds on almost all blocks if one can discard a vanishing fraction
by number, including any empty blocks, and have the limit along
every choice from those retained.

\begin{thm}\label{thm:short}
Under the assumptions of either theorem above, if
\begin{equation}\label{eq:shortconditions}
                    B_0/h\to\infty,\qquad B_0\varrho\to\infty ,
\end{equation}
the same conclusions hold on almost all blocks, with the original
centers. They remain valid on subtracting in addition the mean
of the process within the block. Under \eqref{eq:elementary}
we can also use $Y_j(v)=S_j(v)-j\Delta_v$ throughout, including
the full domain.
\end{thm}

Neither condition in \eqref{eq:shortconditions} can in general
be dropped for the result with the original centers, even for
limits with the Dickman time of \eqref{eq:dick}. For instance,
when $q$ is prime the first condition suffices. Blocks of length
$h\log\log h$ work, whereas blocks of length $10h$ can fail.
Sections~\ref{sec:extensions} and \ref{sec:local} give a range
with convergence on every block, and prove the theorem and
the two limitations.

\section{The complete period and a short sample}\label{sec:comp}

\subsect{Previous results}
For a full period, Hausman and Shapiro \cite{HausShap} computed the
variance of the number of reduced residues in a moving interval.
See also Montgomery and Vaughan \cite{MVReduced}, and the account in
\cite[(1.21) and Lemma~1.5]{GoroSift}. We use their formula in a
probabilistic form. For a primorial it leads to exactly the
Dickman tail in Gorodetsky \cite[Theorem~1.3, (1.14)]{GoroSift}.
The Gaussian main term for higher moments over a period is due
to Montgomery and Soundararajan \cite[Theorem~1]{MSPrimes}, building on
\cite{MVReduced}. The associated problem of adding fractions has been
studied further, in particular for odd moments by Bloom and
Kuperberg \cite{BK}. See also Aryan \cite{AryanResidues} for tuples of
reduced residues. Recent work includes the weighted bounds
for indecomposable relations in \cite[Theorem~1.3]{KerWeights},
the third moment at a varying power cutoff in
\cite[Theorem~1.1]{KerThird}, and the fourth moment studied
in \cite{NouarFourth}. We give a version of the argument with
denominator weights. This lets us keep track of the primes
in a thin difference of two sieves. We only need a small power
saving for the terms without an opposite pair.

There is also finer information for a single count.
At cutoff $h$ see Keraitis \cite{KerLattice} for a lattice
Edgeworth expansion. At every fixed power cutoff the manuscript
\cite[Theorem~1 and Corollary~2]{XiaoCutoff} gives a Gaussian
local limit theorem over a complete period. The word
\emph{local} there refers to the probability of each individual
count. In Theorem~\ref{thm:short} we restrict instead the
starting points. We give no asymptotic for point probabilities.

For approximation of small prime factors in a general sequence
of positive level of distribution, see the total variation
bounds of Gorodetsky \cite{Goro}. Here we need a comparison
for sums over many adjacent positions on the scale of their
centered fluctuations. For short samples, Friedlander and Iwaniec
\cite[Chapter~6, \S10]{FIOpera} treat the variance of sieve weights.
Gorodetsky \cite[Theorem~1.1]{GoroSift} proves an unconditional
asymptotic for the actual count with deterministic center
$h\Delta_v$ in the interval problem, averaged from $0$ to $X$.
For $y=h^v$ his condition (1.7) reads
\[
  \left(1+\frac{\log\log h}{\log y}\right)
              \frac{\log h}{\log\log h}
             \le (1-\eps)\frac{\log X}{\log y}.
\]
It includes our unconditional range at fixed $v$. His theorem
also permits ratios $\log h/\log y$ far outside a compact
subinterval of $(0,\infty)$. In the range of \eqref{eq:elementary}
we will be able to use $j\Delta_v$ as the center in both problems.
For larger $h$, the difference between the density in an
arithmetic sample and the density over the period warrants care,
as discussed in \cite[\S1]{GoroSift}. At $h=\lfloor\exp(L^{3/4})\rfloor$
the theorem here concerns \eqref{eq:ap} and \eqref{eq:vertical}.
No estimate for that difference at the scale of the fluctuations
is needed there.

Gorodetsky, Mangerel and Rodgers \cite{GMR} prove a functional
limit theorem for the squarefrees and more general $\mathcal B$-free
sets. Their sieving set is fixed, with a convergent sum of
reciprocals, and their limit in the length variable is a
fractional Brownian motion. For power-free counts see also
\cite{LocalPowers} on point probabilities and Keraitis
\cite{KerPoly} on moment comparisons for polynomial lengths.
There is an earlier two-parameter process in
\cite[Corollary~12.1]{PowerSheet}. Conditional predictions
of counts free of $r$th powers, $r\ge2$, made as one observes
successive primes give a fractional Brownian sheet of indices
$(1/(2r),1/2)$ after a change of time. Putting $r=1$ in the
prediction problem would leave no positive limiting density.
Here we stop the sieve at a varying finite threshold and study
the actual counts. Our aim is their joint law in length and
prime cutoff in the two arithmetic samples, including the
second moments in the uniform norm. For a different use of
long Dirichlet polynomials in the study of variances, for
convolutions of the von Mangoldt function, see \cite{BCIS}.

\subsect{How the comparison works}
Fix a smooth compactly supported real function $\psi$ equal
to one near zero, with positive support confined to $[0,\sigma]$.
For $y=h^v$ put
\begin{equation}\label{eq:sieve}
 \begin{split}
 P_y&=\prod_{p\le y}p,\qquad
 b_y(n)=\sum_{d\mid(n,P_y)}\mu(d)\psi(\log d/L),\\
 e_y(n)&=A_y(n)-b_y(n).
 \end{split}
\end{equation}
The level $X^\sigma$ can be taken as short as needed for a
given moment. We use three facts.
\begin{enumerate}
\item In the arithmetic samples, the centered error $e_y$ summed
over the positions is small in mean square, even with both
maxima inside the mean. Sections~\ref{sec:blocks} and
\ref{sec:approx} prove a Dirichlet polynomial estimate for this
purpose. It extends the change of prime scale in \cite{Moll}
to a sharp variable cutoff. The square root of the harmonic
sum of the primes crossed in changing $y$ is important here.
Sections~\ref{sec:classes} and \ref{sec:intervals} convert the
estimate into the required maxima. In \eqref{eq:ap} the mean
removes the principal character. In \eqref{eq:vertical} a local
mean removes the low frequencies.
\item Moments of the short sum $b_y$ transfer by counting
solutions of congruences. In the complete period we may use the
full sieve to compute covariances. We can work directly with
$b_y$ for higher moments. Sections~\ref{sec:periodic}--\ref{sec:inc}
carry out both computations, including a fourth moment bound
for an increment in both variables.
\item We choose $\sigma$ separately for each order in the
finite-dimensional distributions. One choice suffices for
tightness. Section~\ref{sec:limit} combines the estimates.
Section~\ref{sec:extensions} gives the unconditional argument.
Section~\ref{sec:local} estimates how much of the squared Fourier
mass can lie in a short arc. This controls local moments down
to the scale in \eqref{eq:shortconditions}.
\end{enumerate}
The assumptions on zeros are explicit throughout, independently
of recent developments concerning these hypotheses \cite{Alpoge}.

We write $\e^z=\exp(z)$, $e(x)=\exp(2\pi i x)$ and
$\wh f(\xi)=\int f(w)\e^{-i\xi w}\dd w$. Constants may depend on
fixed intervals, test functions and moment orders. A bound for a
bounded set of smooth functions with common compact support uses
only finitely many of the derivative bounds for any one estimate.

\section{Prime sums with a sharp endpoint}\label{sec:blocks}

Here and in Section~\ref{sec:approx} we write
$\ell=\log T$ and $u_n=\log n/\ell$. Consider the following
averages of completely multiplicative variables $x_n$.
\begin{description}
\item[Characters.] Take $T$ integral, fix a real height
$|t|\le T^B$ and use $x_n=\chi(n)n^{-it}$. Our measure is
$\vph(T)^{-1}\sum_{\chi\bmod T,\ \chi\ne\chi_0}$.
\item[Heights.] $x_n=n^{-it}$ and we take
$T^{-1}\int_T^{2T}\dd t$.
\end{description}
Here $B$ is fixed and $\chi_0$ denotes the principal character.
Assume GRH for the primitive characters inducing those in the
first average, and RH for the second average. The norms
$\|\cdot\|_k$ include the indicated normalization.

\subsect{The short polynomials}
We spell out the property of these averages used to transfer
moments. Give a monomial in $x_p,\ov{x_p}$ the size $\prod_p p^{a_p}$
where $a_p$ counts occurrences in both orientations, with
multiplicity. Let $J_0$ be a polynomial nonnegative on the product
of the closed unit disks, of monomial sizes $\le T^{1/2}$ and
sum of absolute coefficients $\le T^C$. Then for fixed $C,D$,
\begin{equation}\label{eq:short}
        \E J_0(x)\ll \E J_0(\xi)+O_{C,D}(T^{-D}),
\end{equation}
where $\xi_p$ are independent uniform phases, set to zero for
$p\mid T$ in the character average. In that case we may add the
principal character. Orthogonality then requires $m\equiv n\bmod T$
with $mn\le T^{1/2}$, hence $m=n$. For heights use a smooth
nonnegative majorant of the interval at scale $T$ and integrate
by parts for $m\ne n$, since $|\log(m/n)|\gg T^{-1/2}$.

We record the generality of the proof for other applications.
Instead of the character average we may use any positive measure
of mass at most one on nonprincipal characters of moduli at most
$T^B$, at a common $|t|\le T^B$, under the corresponding zero
hypothesis, provided \eqref{eq:short} holds with independent
$|\xi_p|\le1$ satisfying
\begin{equation}\label{eq:bias}
                      |\E\xi_p|\ll p^{-1/2}.
\end{equation}
Indeed, for the linear blocks below we use the elementary estimate
\begin{equation}\label{eq:linear}
  \left\|\sum c_p\xi_p\right\|_{k}
     \ll \sqrt{k}\left(\sum |c_p|^2\right)^{1/2}
                             +\sum |c_p|p^{-1/2}\qquad (k\ge2).
\end{equation}
This follows by applying the bounded-variable exponential
inequality to the centered real and imaginary parts, then
integrating the tail. It holds also with terms in $\ov{\xi_p}$,
adding the two bounds. For the small Euler product we will use
\eqref{eq:bias} directly.

\begin{lem}\label{lem:prime}
Fix $G\in C^\infty_c((0,\infty))$, $C_0>0$, and take
$1\le H\le J\le 8\ell/\log\ell$ and $2\le k\le C_0 J$.
For $|\omega|\le T^{1/2}$,
\begin{equation}\label{eq:smooth}
 \left\|\sum_p G(Hu_p)x_p p^{-1/2-i\omega}\right\|_k\ll J .
\end{equation}
If $H$ is sufficiently large in terms of the support and
$|\omega|\le T^{1/3}$, then uniformly over intervals $I$,
\begin{equation}\label{eq:sharp}
 \left\|\sum_{Hu_p\in I}G(Hu_p)x_p p^{-1/2-i\omega}\right\|_k
                                                  \ll J^2/H .
\end{equation}
\end{lem}

\begin{proof}
Put $V=\ell/H$, $U=\ell/J$ and $w=t+\omega$.
For a Schwartz function $F$ of compact smooth spectrum the
explicit formula for the inducing primitive character $\chi^*$
gives
\begin{align}
  \sum_\gamma F(V(\gamma-w))
   ={}& O_F\big(\ell/V\big)
     -\frac{1}{2\pi V}\sum_{n\ge2}\frac{\Lambda(n)}{\sqrt n}
       \bigg(\chi^*(n)n^{-iw}\wh F\left(\frac{\log n}{V}\right)
                 \notag\\
   &\hspace{113pt}
           +\ov{\chi^*(n)}n^{iw}\wh F\left(-\frac{\log n}{V}\right)
       \bigg).                                        \label{eq:exp}
\end{align}
Here the zeros are $1/2+i\gamma$ with multiplicities. In the
height average $\chi^*=1$. For the formula, integrate the
logarithmic derivative of the completed function on $2$ and $-1$
against $F(V((s-1/2)/i-w))$, using the functional equation on
the latter line. The usual local partial fraction bound
\cite[Chapter~5]{IK} permits horizontal sides away from the
zeros tending to infinity. Shift the gamma integrals to the
critical line and apply Stirling. In the two Dirichlet series,
shift term by term to obtain \eqref{eq:exp}. The tests at the
poles $0,1$ occur only for heights, where $|w|\asymp T$.
For spectrum in $[-c,c]$ they are $O_{F,d}(\e^{cV/2}T^{-d})$
for every fixed $d$ by Fourier inversion. The same calculation
applies at $U$ in place of $V$.

Take $\wh F(u)=G(u)/u$ on $u>0$ and zero otherwise. The
first powers in \eqref{eq:exp} give the sum in \eqref{eq:smooth}
up to a constant and a deletion at primes of the modulus $q'$.
This costs $O(\sum_{p\mid q'}\log p/(V\sqrt p))=O(H)$.
Prime squares cost $O(V^{-1}\sum_{p\le \exp(cV)}(\log p)/p)=O(1)$,
and higher powers are absolutely summable.
For any fixed $\delta>0$ choose a nonnegative Schwartz function
$F_0$ of smooth spectrum in $[-\delta,\delta]$ with
\[
        F_0(z)\ge\sup_{|z'|\ge |z|}|F(z')|\qquad(z,z'\in\R).
\]
For example, take a squared modulus of half the bandwidth,
at least one on $[-1,1]$, and sum its integer translates with
coefficients given by the suprema of the right side on each
translated interval. These coefficients decay rapidly.
Since $\gamma$ is real and $U\le V$, the absolute zero sum
is bounded by $\sum_\gamma F_0(U(\gamma-w))$.

The second application of \eqref{eq:exp} thus gives a pointwise
bound by a constant times $J$ plus the absolute value of a
linear sum in $x_p,\ov{x_p}$ with coefficients
$O(Ju_p/\sqrt p)$ supported on $u_p\le\delta/J$.
These coefficients are independent of the family member.
Indeed, after excluding primes dividing the modulus, the
character and the varying height enter through $x_p$ or its
conjugate. The extra twist $p^{-i\omega}$ is common.
Both sums $\sum|c_p|^2$ and $\sum|c_p|/\sqrt p$ are bounded.
Round $C_0J$ up to an even integer, at least two.
Choosing $\delta$ small enough, we can apply \eqref{eq:short}
to the absolute power of this sum. The monomial sizes are
at most $T^{1/2}$ and the coefficient mass is polynomial in $T$,
since the mass for one copy is $\ll T^{O(1/J)}$.
Equation \eqref{eq:linear} gives a norm $O(\sqrt J)$ for
the linear term, proving \eqref{eq:smooth}.

\subsect{Introducing the endpoint}
Suppose $\supp G\subset[c_1,c_2]$ with $c_1>0$ and fix
$C_1>c_2+2$. Resolve a step at either endpoint into a smooth
step of width one and differences of smooth steps of successive
dyadic widths $\lambda$, stopping at $\lambda\asymp\e^{-C_1V}$.
One may use a fixed smooth transition constant outside $[-1,1]$
dilated about the endpoint. The remaining discrepancy concerns
at most one prime per endpoint, by the spacing of $\log n/V$.
After a fixed smooth localization to the support of $G$, the
first term has bounded Fourier integral norm. Each difference
is a translate and dilate of a fixed compact smooth function
and has the same bound. Its Fourier tail past $T^{1/3}$ is
$O_D(T^{-D})$ for each $D$ if $H$ is sufficiently large, since
$\lambda\gg T^{-C_1/H}$. The shifted heights in the retained
integral are within the range of \eqref{eq:smooth}.
Consequently each piece has norm $\ll J$ even at order
$2(C_0+1)J$.

For a piece of width $\lambda$ we also have
$\sum 1/p\ll\lambda^\epsilon$ over its support, for some
fixed $\epsilon>0$. For $\lambda\ge V^{-2}$ use the prime
number theorem with error saving any fixed power of the logarithm
and partial summation on the two endpoints. For smaller
$\lambda$ summation over all integers gives
$O(\lambda V+\e^{-c_1V})$. Use $\lambda\gg\e^{-C_1 V}$.
At an even order $2j\asymp H$ with a sufficiently small constant
we can thus apply \eqref{eq:short} directly to the piece.
Indeed $2jc_2/H<1/2$, and the absolute coefficient mass is
polynomial in $T$. By \eqref{eq:linear} its norm is
$O(\sqrt H\,\lambda^{\epsilon/2})$, decreasing $\epsilon$ if
needed. The error in \eqref{eq:short} can be absorbed since
$\lambda^j\ge T^{-O(1)}$. Interpolation gives
$O(J\lambda^{cH/J})$ at order $k$, for some $c>0$, also
valid for $k\le2j$ by monotonicity. Summing the dyadic widths
gives \eqref{eq:sharp}.
\end{proof}

\section{A mean power estimate for the sieve error}\label{sec:approx}

For $W,\psi$ smooth of compact support on $\R$ with $\psi=1$
near zero let
\begin{equation}\label{eq:errorpoly}
  F_y=\sum_n\frac{x_n}{\sqrt n}W(u_n)
            \bigg(A_y(n)-\sum_{d\mid(n,P_y)}\mu(d)\psi(u_d)\bigg).
\end{equation}
The scale for $\psi$ here is $\ell$, also when $T\ne X$.

\begin{prop}\label{prop:fund}
In the averages of Section~\ref{sec:blocks}, including the
general character version of \eqref{eq:short}--\eqref{eq:bias},
fix a positive integer $r$. Put
\[
  U_*=\min\left(\frac{\ell}{\log y'},\frac{\ell}{\log\ell}\right),
   \qquad \lambda=\sum_{y<p\le y'}\frac1p.
\]
For $2\le y\le y'\le y^2$ and $U_*$ sufficiently large,
\begin{equation}\label{eq:fund}
   \|F_{y'}\|_{2r}\ll\exp(-c_r U_*\log U_*),\qquad
   \|F_{y'}-F_y\|_{2r}\ll \sqrt\lambda\,
                                 \exp(-c_r U_*\log U_*).
\end{equation}
Here $c_r>0$ may depend on the fixed data. The bounds are
uniform on bounded sets of test functions with common compact
support and a common neighborhood on which $\psi=1$.
\end{prop}

\begin{proof}
If $y'\le\sqrt\ell$, the expression in parentheses in
\eqref{eq:errorpoly} vanishes for large $T$, since
$\log P_{y'}=O(\sqrt\ell)$. Otherwise start with
$J_1=\ell/\log y'<2\ell/\log\ell$. Use the scales
$J=2^jJ_1$, $j\ge0$, stopping at the first one with
$T^{1/J}\le\sqrt\ell$. In particular $J\le4\ell/\log\ell$.
We take $U_*$ large enough that Lemma~\ref{lem:prime} applies
with a sharp endpoint at the scales comparable to or larger
than $J_1$.

\subsect{Two indices in the Euler product}
Write $y_0=y$ or $y'$. We distinguish two copies $z_p,w_p$
of the weight $x_p/\sqrt p$. A term in
\[
          \mathcal Z=\prod_p(1-\rho(u_p)z_p)^{-1}
                               \prod_{p\le y_0}(1-w_p)
\]
has total integer $n$ and second integer $d$, the product
contributed by the $w$ variables. Here $\rho$ is smooth,
$0\le\rho\le1$, equal to one on $[0,A]$ and zero from $A+1$
onwards, where $A\ge4$ is larger than the upper endpoint of
$\supp W$. Multiplication of each term by
$W(u_n)(1-\psi(u_d))$ and summation, denoted by square brackets
with this multiplier, gives $F_{y_0}$. This follows by
inclusion-exclusion, since $\rho=1$ at every contributing prime.

Split $\mathcal Z=A_J B_J$ with
\[
 B_J=\prod_{u_p\le1/J}(1-z_p)^{-1}
            \prod_{\substack{u_p\le1/J\\p\le y_0}}(1-w_p).
\]
Choose $0<\eta<1/(1000r)$ with $\psi=1$ on $[0,3\eta]$.
Take $\kappa$ smooth, equal to one on $[0,\eta]$ and zero
on $[2\eta,\infty)$. Let
\[
   F_{y_0,J}=\big[A_J[B_J]_{\kappa(u_n)}\big]_
                                 {W(u_n)(1-\psi(u_d))},
\]
where the inner cutoff uses just the integer in $B_J$.
At $J_1$ the result is zero. Indeed all $w$ variables are in
$B_{J_1}$ and $u_d\le2\eta$ there after truncation.
At every step $B_{2J}$ is identical for the two choices of
$y_0$, since $(y')^{1/2}\le y$.

\subsect{Prime blocks}
Use the expansions in formal power series
\begin{equation}\label{eq:PQ}
       A_J=\exp\left(\sum_H P_H+R\right),\qquad
       B_J/B_{2J}=\exp(Q+U).
\end{equation}
Here $P_H$ and $Q$ have degree one, and $R,U$ have degrees
at least two at a single prime. In $Q$ the prime range is
$1/(2J)<u_p\le1/J$ and the $w$ term is included for $p\le y_0$.
In $A_{J_1}$ there are only $z$ terms. For its linear sum use
a smooth dyadic partition above $1/J_1$ with at most one
sharp endpoint. Explicitly take $\kappa_0$ smooth, one on
$[0,1]$ and zero beyond 2. With $H_0$ the largest power of
two $\le J_1$, split the weight on $u>1/J_1$ as
\[
 \rho(u)-\kappa_0(u)
 +\sum_{H=1,2,4,\ldots<H_0}
               (\kappa_0(Hu)-\kappa_0(2Hu))+\kappa_0(H_0 u).
\]
Only the last term needs the restriction $u>1/J_1$. For
$A_J$ add the linear terms from the preceding ranges of $Q$.
Thus there are boundedly many blocks per dyadic scale, with
$1\le H\le J$ and $1/(2H)\le u_p\le (A+1)/H$. Repeated scales
are counted separately. The sharp blocks have $H\ge J_1/2$.
A smooth factor equal to one on $[1/2,2]$ and supported away
from zero can be inserted for these blocks.

Let $\mathcal A$ denote the sum of absolute coefficients
including the $1/\sqrt n$ weights. A superscript $+$ means that
we multiply each term by $J^{\gamma_0 Ju_n}$ with
$\gamma_0=1/1000$. Then
\begin{equation}\label{eq:massR}
       \mathcal A(R)\ll\log(2J),\qquad
       \mathcal A(U)+\mathcal A(U^+)\ll J^{2\gamma_0}.
\end{equation}
Indeed, sum the geometric tails beginning at degree two.
For $U^+$ each factor costs at most $J^{\gamma_0}/\sqrt p$
and $p>T^{1/(2J)}\ge\ell^{1/8}$. The sum of $1/p$ over
this range up to $T^{1/J}$ is bounded. For $R$ use Mertens'
estimate from $T^{1/J}$ to $T^{A+1}$. These bounds apply
in the exponent when estimating $\exp R,\exp U$.

Expand the linear exponentials using multiplicities $r_H$
and $m$ for $P_H$ and $Q$. Before any Fourier separation we
can restrict them to
\begin{equation}\label{eq:budget}
        \sum_H r_H/H +m/J\le E,\qquad E=4(A+1),
\end{equation}
by the lower bounds on $u_p$ and the support of $W$.
All the other log sizes are nonnegative.

\subsect{The small product after a change of weight}
Let $\omega$ be smooth, equal to one on $[0,2\eta]$ and zero
from $3\eta$ onwards. For $B=B_{2J}$ or $B_{2J}^+$,
\begin{equation}\label{eq:small}
  \left\|[B]_{\omega(u_n)\exp(i\alpha u_n+i\beta u_d)}
          \right\|_{8r}
                  \ll (2+|\beta|)^{C_r}\exp(O_r(J)).
\end{equation}
The $8r$-th absolute power is a nonnegative polynomial of
monomial sizes at most $T^{24r\eta}$ and of polynomial
coefficient mass. For the latter, each integer $n\le T^{3\eta}$
has at most as many choices of $d$ as divisors, and
$\gamma_0J\log J/\ell\le1/100$ for large $T$.
Apply \eqref{eq:short}. Only in the independent model do we
separate $\omega$ by Fourier inversion. At each frequency the
local factor is
\[
            \frac{1-\xi_p t_p\e^{i\beta u_p}}{1-\xi_p t_p},
 \qquad |t_p|=\frac{1}{\sqrt p}\quad\text{or}\quad
              \frac{J^{\gamma_0 Ju_p}}{\sqrt p}.
\]
It is one plus $\xi_p t_p(1-\e^{i\beta u_p})/(1-\xi_p t_p)$.
As $|t_p|\le p^{-1/2+1/100}$, Taylor expansion and
\eqref{eq:bias} bound the local $8r$-th absolute moment by
\[
        1+O_r\left(\min(1,|\beta|u_p)
                         (|t_p|/\sqrt p+|t_p|^2)\right).
\]
At the unweighted radii the sum of the errors is
$O_r(1+\log(2+|\beta|))$, by splitting at
$u_p=1/(1+|\beta|)$ and using Mertens' estimates. The increase
in this bound costs at most a constant times
\[
        \sum_{u_p\le1/(2J)}
          \frac{J^{2\gamma_0 Ju_p}-1}p
                        \ll J^{2\gamma_0}\log(2J).
\]
Here $\sum_{u_p\le1/J}u_p/p\ll1/J$. Independence and the
integrability of $\wh\omega$ now give \eqref{eq:small}.

\subsect{One step}
In $F_{y_0,2J}-F_{y_0,J}$ denote by $b_1,d_1,u_1$ the
log sizes, divided by $\ell$, of the terms from
$B_{2J}, Q^m,\exp U$, respectively. Denote the two log sizes
of the full product by $w_1,w_2$. The multiplier is
\begin{equation}\label{eq:stepweight}
     W(w_1)(1-\psi(w_2))
                    \big(\kappa(b_1)-\kappa(b_1+d_1+u_1)\big).
\end{equation}
We keep $\omega(b_1)$ on $B_{2J}$ since the difference vanishes
for $b_1\ge2\eta$. In each of the five coordinates above insert
a smooth compact factor equal to one on $[0,A]$.
They do not change any contributing term. Separate the resulting
multiplier in five variables by Fourier inversion.
This puts unitary twists on the prime sums, constant in frequency
within each of the two kinds of term in a block.
For \eqref{eq:small} the frequency $\beta$ comes from $w_2$.

For $m\ge \eta J/8$ keep $j_0=\lfloor\eta J/16\rfloor$
copies of $Q$ and take their product in norm $8r$.
By \eqref{eq:short} and \eqref{eq:linear} this costs
$(C_r\sqrt J)^{j_0}$, since $8rj_0/J<1/2$ and
$\sum_{1/(2J)<u_p\le1/J}1/p\ll1$. For smaller $m$ take $j_0=0$.
Take the small product in norm $8r$ by \eqref{eq:small}.
In norm $8r$ for the remaining linear product use H\"older at
the total order, at most $8rEJ$, on individual copies.
Lemma~\ref{lem:prime} gives $O(J)$ per copy apart from factors
$J/H$ for sharp blocks. Their product is at most
$\exp(\sum_H Jr_H/H)\le\exp(EJ)$. These three $8r$ bounds
leave room in H\"older for a fourth group, used below.
Apply \eqref{eq:massR} to the other factors.

After division by factorials the common cost of the linear
terms, before the saving $J^{-j_0/2}$, is at most
\begin{equation}\label{eq:fac}
   \sum_{\eqref{eq:budget}}
     \frac{(C_rJ)^{m+\sum r_H}}{m!\prod_H r_H!}
     \le\exp\left(EJ+C_rJ(\e^{-1}+\sum_H\e^{-J/H})\right)
     =\exp(O_r(J)).
\end{equation}
Indeed insert $\exp(EJ-m-\sum_H Jr_H/H)\ge1$ and sum freely.
For $m\ge\eta J/8$ the saving therefore gives a bound
$\ll\exp(-cJ\log J)$ in norm after integration.

For smaller $m$, $d_1\le m/J<\eta/8$. Thus \eqref{eq:stepweight}
requires $b_1+u_1\ge3\eta/4$. Use the extra weights in $B_{2J}^+$
and $\exp(U^+)$ and multiply \eqref{eq:stepweight} by
\[
            J^{-\gamma_0J(b_1+u_1)}\,\theta(b_1+u_1),
\]
where $\theta$ is smooth, vanishes below $\eta/2$ and equals
one from $3\eta/4$ onwards. The Fourier integral norm with any
fixed polynomial weight is now $\ll J^{C-\gamma_0 J\eta/2}$
by taking finitely many derivatives. This absorbs the loss
in \eqref{eq:small} and, by \eqref{eq:massR} and \eqref{eq:fac},
gives the same bound $\ll\exp(-cJ\log J)$.

\subsect{Changing the threshold}
For the difference between the two steps at $y'$ and $y$,
the multiplier, the degree constraint and $B_{2J}$ are common.
Only the block covering $y<p\le y'$ and its higher terms
can change. The interval is open at $y$ and closed at $y'$,
including when either endpoint is prime. This is the new block at $J=J_1$ and a previous
block thereafter. A change in $\exp R$ or $\exp U$ costs an
extra $O(J^{2\gamma_0}\lambda)$ by telescoping the exponential
and applying the local estimates of \eqref{eq:massR} on just
these primes. For a change in a linear power, telescope the
copies and put the changed copy alone in the fourth $8r$ group.
It costs $O_r(\sqrt\lambda)$ by \eqref{eq:short} and
\eqref{eq:linear}, since $8r/J_1<1/2$ for large $U_*$ and
$\lambda\ll1$. If nonzero, $\lambda\ge1/y'$, so the transfer
error is harmless. There are $O(J)$ choices for the changed
copy, and $j_0$ other copies of $Q$ remain available whenever
$j_0>0$. We obtain the extra factor $\sqrt\lambda$ after
decreasing $c$.

\subsect{Tails and the last scale}
For all separations just made the Fourier variables may be
restricted to $[-T^{1/3},T^{1/3}]$, with error $O_D(T^{-D})$
for every fixed $D$. Indeed the shifts in the retained sums
are $O(T^{1/3}/\ell)$, and each fixed derivative of the
multipliers costs at most a power of $\ell$. The mass of a
linear copy at scale $H$ is $\ll T^{O(1/H)}$, so
\eqref{eq:budget} bounds the product of masses by a polynomial
in $T$. The number of degree choices is also polynomial, by
\eqref{eq:fac} with $C_r>E$. Use \eqref{eq:massR} and the
cutoff $\omega$ for the other factors, then integrate by parts.
The transfer errors in the retained products can likewise be
made smaller than any fixed negative power of $T$ before
taking their fixed-order norms. In using \eqref{eq:linear}
for $j_0$ copies one takes the $8r$-th root of the estimated
moment of the product. Since $J\log J\le4\ell$ for large $T$,
these errors are admissible.

At the last scale all primes in $B_J$ are at most $\sqrt\ell$.
Even weighted by $n^{1/32}$ its absolute mass is
$\le\exp(O(\sqrt\ell))$, by bounding the local factors by their
absolute series. The part affected by $\kappa$ has mass
$\ll\exp(-\eta\ell/32+O(\sqrt\ell))$ without the extra power.
For each such term keep its phase bounded by one and translate
the two log sizes in $W(w_1)(1-\psi(w_2))$ for $A_J$.
The shifts are in $[0,A]$. The argument using
\eqref{eq:budget}, \eqref{eq:massR} and \eqref{eq:fac}, now
with no small product or $Q$, gives norm $\le\exp(O(J))$.
As $J=o(\ell)$ the last error is exponentially small in $\ell$.
It absorbs $\sqrt\lambda$ for the difference when $\lambda>0$
by $1/y'=\exp(-\ell/J_1)$ and a sufficiently large lower bound
on $U_*$. When $\lambda=0$ the difference is identically zero.
Summing the steps from $J_1\ge U_*$ proves \eqref{eq:fund}.
\end{proof}

\section{Uniform replacement in reduced classes}\label{sec:classes}

Return to $L=\log X$ and \eqref{eq:size}. For either arithmetic
experiment use $Y_j(f)$ for the operation in \eqref{eq:ap} or
\eqref{eq:vertical} applied to a function $f$ in place of
$A_{h^v}$. The error $e_y$ now uses $L$ as in \eqref{eq:sieve}.
We will prove
\begin{equation}\label{eq:max}
 \E\max_{\substack{0\le j\le h\\ a\le v\le b}}
             |Y_j(e_{h^v})|^2\ll_{A,\psi} h L^{-A}
                       \qquad(A>0)
\end{equation}
under the zero hypothesis of each experiment. Condition
\eqref{eq:omission} is unnecessary.

\subsect{Two elementary maxima}
Consider $f=e_{y'}$ or $e_{y'}-e_y$ with
$h^a\le y\le y'\le h^b$, $y'\le y^2$. Use $\lambda_f=1$
in the first case and $\lambda_f=\sum_{y<p\le y'}1/p$ in the
second. In any estimates proportional to $\lambda_f$ we can
pass to the maximum over $v$ at a cost $O(L^2)$ as follows.
Split $[a,b]$ into boundedly many intervals $[a_0,b_0]$ with
$b_0<2a_0$. Start at $a_0$ and list the intervening primes
in order, padding with zero changes to a power of two.
Each prefix is a union of at most one cell per depth in the
dyadic partition. The squared maximum is therefore bounded
by $O(1+\log h)$ times the sum of squared increments over
the cells, plus a constant times the squared starting value.
At each depth $\sum\lambda_f\ll1$ by Mertens' estimates.
The argument applies also to a norm on a vector of counts.
For a maximum over the length index we will use the same
partition, this time summing the lengths of the cells at each
depth.

\subsect{The sum of variances on one partition}
In \eqref{eq:ap} take $T=q=X$ and choose a smooth compactly
supported $W$ equal to one on $[0,2]$. Put
\[
  F_\chi(t)=\sum_n f(n)W(\log n/L)\chi(n)n^{-1/2-it}.
\]
By Proposition~\ref{prop:fund}, uniformly in $|t|\le X^8$,
\begin{equation}\label{eq:apdir}
       \frac1{\vph(q)}\sum_{\chi\ne\chi_0}|F_\chi(t)|^2
                         \ll_A \lambda_f L^{-A}
\end{equation}
for every $A$, since $U_*\gg_b\min(s,L/\log L)$.

Partition $(M,2M]$, $q\le M\le 2qh$, into $K$ consecutive
equal intervals $I_l$ with integer endpoints, with
$M$ and $M/K$ multiples of $q$. We claim
\begin{equation}\label{eq:cell}
 \frac1{\vph(q)}\sum_{\chi\ne\chi_0}\sum_{l=1}^K
       \bigg|\sum_{n\in I_l}f(n)\chi(n)\bigg|^2
                  \ll_A M\lambda_f L^{-A}.
\end{equation}
Shift each endpoint by $1/2$ and let $[a_l,b_l]$ be the
corresponding interval in $w=\log(n/M)$. Convolve
$\e^{w/2}\ind_{[a_l,b_l]}(w)$ with a common nonnegative
smooth kernel of width $X^{-4}$, supported on
$[-X^{-4},X^{-4}]$ and normalized so its integral against
$\e^{-w/2}$ is one. Call the resulting function $g_l$.
Then $g_l(\log(n/M))=\sqrt{n/M}\,\ind_{I_l}(n)$ at every
positive integer, for large $X$.

For $\sum|c_l|^2=1$ and $R\ge1$,
\begin{equation}\label{eq:planch}
 \int_{R\le |t|\le 2R}
          \bigg|\sum c_l\wh g_l(t)\bigg|^2\dd t
                              \ll\min(1/K,1/R).
\end{equation}
The first bound is Plancherel before convolution, using
disjointness. It holds also on $|t|\le1$. For $R\ge K$,
integrate the exponentials on the intervals explicitly.
There is a common factor $(1/2-it)^{-1}$ and an endpoint
sum with coefficients of bounded squared sum after merging
coincident endpoints. Distinct log endpoints are separated
by $\gg1/K$. Majorizing the integral by a smooth nonnegative
weight at scale $R$, the absolute row sums of the resulting
matrix are $\ll R\sum_{m\ge0}(1+mR/K)^{-2}\ll R$, which
proves the other bound.

By inversion, each sum in \eqref{eq:cell} is
$\sqrt M/(2\pi)$ times the integral of $\wh g_l(t)M^{-it}F_\chi(-t)$.
Duality in $l$, then Cauchy's inequality and \eqref{eq:planch},
bound the sum of the squares on a frequency block by
\[
           \ll M\min(1/K,1/R)
                  \int_{R\le|t|\le2R}|F_\chi(-t)|^2\dd t.
\]
Use the analogous low block and \eqref{eq:apdir}.
Beyond $X^8$ the transform of the kernel is
$O_d((1+|t|X^{-4})^{-d})$ for each fixed $d$.
The trivial divisor bound gives a polynomial estimate for
$F_\chi$, so the tail saves any fixed power of $X$.
If $\lambda_f\ne0$ it is at least $h^{-b}$. The case of
zero needs no estimate. Summing the $O(L)$ blocks proves
\eqref{eq:cell} after increasing $A$.

\subsect{Returning to positions}
Orthogonality gives for each $I_l$ the variance of the count
weighted by $f$ in the random reduced class as
\[
         \frac1{\vph(q)^2}
             \sum_{\chi\ne\chi_0}
                       \bigg|\sum_{n\in I_l}f(n)\chi(n)\bigg|^2 .
\]
Thus the sum of these variances is $\ll_A (M/q)\lambda_f L^{-A}$
by \eqref{eq:cell}, absorbing $q/\vph(q)\ll L$. For the first
interval $(0,q]$ split the integers above one into dyadic
ranges, rounding endpoints down. The proof of \eqref{eq:cell}
with $K=1$ uses only that $n\asymp M$ on each such range
and that $W=1$ there. It gives the same conclusion for
$(0,q]$ by Cauchy's inequality, since $f(1)=0$.
Beyond this first position take $M=q,2q,4q,\ldots$ up to
$qh$, subdividing down to length $q$. The sum of $M/q$
over the outer ranges is $O(h)$. Using the two maxima above
and absorbing fixed powers of $L$ proves \eqref{eq:max} for
progressions.

\section{Removing low frequencies in short intervals}\label{sec:intervals}

Take $f,\lambda_f$ as in Section~\ref{sec:classes}. Let $W$
be smooth, supported in $(0,1.1)$ and equal to one on a
neighborhood of 1. Put
\[
  F(t)=\sum_n f(n)W(\log n/L)n^{-1/2-it},\qquad T_0=X^{1/10}.
\]
On each dyadic block $T\le|t|\le2T$ with $T_0\le T\le X^6$,
Proposition~\ref{prop:fund} and conjugation give
\begin{equation}\label{eq:vdir}
       T^{-1}\int_{T\le|t|\le2T}|F(t)|^2\dd t
                                 \ll_A \lambda_f L^{-A}.
\end{equation}
The test functions in \eqref{eq:errorpoly} are now
$W(u\log T/L)$ and $\psi(u\log T/L)$. Their scale ratios
remain in a fixed compact subset of $(0,\infty)$.

Subtract from the signed measure with masses $f(n)W(\log n/L)$
at $n$ the measure of density
\[
        g(z)=\frac{1}{2\pi}\int_{-T_0}^{T_0}
                                  F(t)z^{-1/2+it}\dd t
                       \qquad(z>0).
\]
Call the remaining measure $\omega$. The trivial estimate
$F(t)\ll X^{0.55} L$ by $|f(n)|\ll\sum_{d\mid n}1$ gives
\begin{equation}\label{eq:gprime}
                 \sup_{X/2\le z\le4X}|g'(z)|\ll X^{-0.7}.
\end{equation}
The low frequency part itself need not be small.

For $0<\delta\le1/2$ multiplicative Plancherel gives
\begin{align}
 \frac1X\int_{X/2}^{4X}
          |\omega((z,z+\delta z])|^2\dd z
  &\ll X\int_{|t|>T_0}|F(t)|^2
       \left|\int_1^{1+\delta}u^{-1/2+it}\dd u\right|^2\dd t
     \notag\\
  &\ll_A X\delta\lambda_f L^{-A}+X^{-3}.             \label{eq:relative}
\end{align}
Indeed the function to transform in $\log z$ is
$z^{-1/2}\omega((z,z+\delta z])$. Either convention at an endpoint of a jump gives the same
integral. Each mass has transform
given by its term in $F(t)$ times the displayed multiplier.
Integrating the density over the same interval cancels exactly
$|t|\le T_0$ in this transform. Use
$O(\min(\delta,1/|t|))$ for the multiplier, sum \eqref{eq:vdir}
over the blocks, and use the trivial estimate beyond $X^6$.

For an integer $1\le j\le N$ write the increment from $x$ to
$x+j$ as the difference of the two increments ending at
$x+j+w$, where $j\le w\le 2j$. Average the squared bound
over $w$. In the first integral put $z=x$ and
$\delta=(j+w)/z$, and in the second put $z=x+j$ and
$\delta=w/z$. In both cases $\dd w=z\dd\delta$ with
$\delta\asymp j/X$. Thus \eqref{eq:relative}, integrated over
an interval of length $O(j/X)$ and multiplied by $O(X/j)$,
gives
\[
        \E_x|\omega((x,x+j])|^2\ll_A j\lambda_f L^{-A}.
\]
This holds with $x$ translated by any fixed amount in $[0,N]$.
As before one can absorb $X^{-3}$ whenever $\lambda_f>0$.
This passage between relative and absolute lengths follows
the argument of Saffari and Vaughan \cite[Lemma~7]{SV}.

Apply the length maximum in Section~\ref{sec:classes} for
$j\le h$, padding to the next power of two. For the subtracted
term $(j/N)\omega((x,x+N])$ use just the last estimate, giving
$O_A(h^2\lambda_f L^{-A}/N)$ for the squared maximum.
The density $g$ contributes at most $O(h N X^{-0.7})$
pointwise by \eqref{eq:gprime}, since a constant density
cancels. This error is negligible even for the smallest
positive $\lambda_f$. The original weights $W$ equal one
throughout these intervals. The maximum over the prime
threshold now proves \eqref{eq:max} in the interval problem.

\section{Covariances over a complete period}\label{sec:periodic}

Take $P(v)=\prod_{p\le h^v,\ p\nmid q}p$ and draw $z$ uniformly
modulo $P(b_*)$. At threshold $v$ we use
\[
  \mathcal S_v(m)=\ind_{(m,P(v))=1},\qquad
  \mathcal D_v(m)=\sum_{d\mid(m,P(v))}\mu(d)\psi(\log d/L).
\]
The positions are $m=z+i$, $0\le i<j$. Use $\E_0$ for this
average. We first compute the answer for $\mathcal S_v$, then
compare the two counts.

\subsect{The variance formula}
Let $\Delta=\Delta_v$ and $P=P(v)$. Independently retain
each prime $p\mid P$ with probability $1/(p-1)$, and let
$d$ be the product of those retained. This choice includes
the certain retention of 2 if it is available.
The variance $V_v(j)$ of the count of $\mathcal S_v$ over $j$
positions, $j\ge1$, has the form
\begin{equation}\label{eq:randomD}
     \frac{V_v(j)}{j\Delta}=
        \E\left(\frac{F_j(d)}{jd}\right)\le1,\qquad
       F_j(d)=d^2\{j/d\}(1-\{j/d\}).
\end{equation}
This is the formula of \cite{HausShap} over a complete period.
For a direct proof consider two positions $i,k$. By the
Chinese remainder theorem,
\[
 \E_0\mathcal S_v(z+i)\mathcal S_v(z+k)
     =\prod_{p\mid P}\left(1-\frac2p+\frac{\ind_{p\mid i-k}}p\right)
     =\Delta\Prob(d\mid i-k).
\]
In fact the factor on the right, after division by $1-1/p$,
is the probability that $p$ was discarded or divides $i-k$.
Also $\E(1/d)=\Delta$ by the same local calculation.
Subtract $\Delta^2$ and sum over $0\le i,k<j$.
For $j=md+r$ with $0\le r<d$, the number of congruent pairs
is $dm^2+2mr+r$. Subtracting $j^2/d$ leaves $r(1-r/d)$,
which is $F_j(d)/d$ and is at most $j$.

We will use the equivalent grid identity for
$K_j(\alpha)=\sum_{0\le i<j}e(i\alpha)$,
\begin{equation}\label{eq:varsum}
             \sum_{a'=1}^{d-1}|K_j(a'/d)|^2=F_j(d)\le jd .
\end{equation}
Indeed, by orthogonality the left side is $d$ times the same
pair count minus $j^2$.

\subsect{The limiting variance}
Assume $\nu_X\to\nu$ as in Section~\ref{sec:start}. For fixed
real $w$ the log moment generating function of $\log d/\log h$
is
\[
 \sum_{p\mid P}\log\left(1+\frac{\exp(w z_p)-1}{p-1}\right)
              =\int_0^v\frac{\exp(wu)-1}{u}\dd\nu_X(u)+o(1).
\]
The error follows by summing $O_w(z_p/p^2)$, treating $p=2$
separately. The integrand is continuous at zero and the limiting
measure has no atom at the upper endpoint. Thus
$\log d/\log h$ converges in law to $Z_v$ of \eqref{eq:clock}.
That law has no atom at 1. Indeed, for jumps above any fixed
$\epsilon>0$ the only possible atom of their sum is at zero,
of mass $\exp(-\int_\epsilon^v\dd\nu(u)/u)$ when $\epsilon<v$.
For infinite total intensity this bounds every atom of the full
sum by a quantity tending to zero. At finite total intensity
the same compound Poisson argument applies on $(0,v]$.
In particular $\Prob(Z_v>1)$ is continuous in $v$, since the
mean total size of jumps between two levels is at most the
distance between them.

If $j/h$ tends to a positive constant, $F_j(d)/(jd)$ tends
uniformly to zero for $d\le h^{1-\epsilon}$ and to one for
$d\ge h^{1+\epsilon}$. By \eqref{eq:randomD},
\begin{equation}\label{eq:modelvar}
       \frac{V_v(j)}{j\Delta_v}\longrightarrow\Prob(Z_v>1).
\end{equation}
Also $\Delta_1/\Delta_v\to R(v)$ uniformly for $a\le v\le b$,
by taking logarithms and using weak convergence on the compact
interval bounded away from zero between $\min(a,1)$ and $b_*$.
The error from squares of reciprocals there tends to zero.
Uniformity follows by monotonicity and continuity of the limit.
In particular $\Delta_v\asymp_{a,b}\Delta_1$ and
$\Delta_v^{-1}\ll_{a,b}\log h$ by Mertens' estimate.

For $\dd\nu=\dd u$ the transform gives $Z_v$ of law $vZ$.
For completeness, write $M(w)=\E\exp(-wZ)$. Differentiation
gives $-M'(w)=M(w)\int_0^1\exp(-wu)\dd u$. Thus the measure
$z\,\dd\Prob_Z(z)$ is the convolution of the law of $Z$ with
Lebesgue measure on $[0,1]$. There is no atom at zero by
infinite intensity. On $(0,1)$ the distribution function $F$
therefore satisfies $zF'(z)=F(z)$, so $F(z)=cz$ there.
The classical integral for Euler's constant gives
$\lim_{w\to\infty}wM(w)=\exp(-\gamma)$, hence $c=\exp(-\gamma)$.
The upper tail at any finite positive level is positive by
considering the jumps in $[1/2,1]$.

\subsect{From one threshold to two}
Condition on $z$ modulo $P(v)$ and take $w\ge v$.
The conditional expectation of $\mathcal S_w(z+i)/\Delta_w$
is $\mathcal S_v(z+i)/\Delta_v$ at every position.
For centered counts of lengths $j,k$ divided by their respective
densities the covariance is consequently
\begin{equation}\label{eq:cov}
               \frac{V_v(j)+V_v(k)-V_v(|j-k|)}{2\Delta_v^2},
\end{equation}
by translation invariance, with $V_v(0)=0$.
Multiplication by $\Delta_1/h$ and \eqref{eq:modelvar} yield
the covariance asserted in the theorems. Lengths $o(h)$ use
just \eqref{eq:randomD}. The function
$\tau(v)=R(v)\Prob(Z_v>1)$ is continuous and nondecreasing
by \eqref{eq:clock} and the Poisson construction.

\begin{lem}\label{lem:close}
For every $A>0$ the centered sum of $\mathcal S_v-\mathcal D_v$
over $j$ consecutive positions has second moment
$\ll_A j L^{-A}$ uniformly in $v$ and $j\ge1$.
\end{lem}

\begin{proof}
Choose $\epsilon>0$ with $\psi=1$ on $[0,\epsilon]$.
At a reduced frequency of denominator $D>1$ dividing $P(v)$
the coefficient of the difference has modulus
\[
 \left|\sum_{D\mid d\mid P(v)}
                 \frac{\mu(d)}d(1-\psi(\log d/L))\right|
 \ll D^{-1+\theta}\exp(-\epsilon\theta L)
                     \prod_{p\le y}(1+p^{-1+\theta}),
       \qquad y=h^v,\quad \theta>0.
\]
Use $\sum^*|K_j(a'/D)|^2\le F_j(D)\le jD$.
Summing the squares in Parseval now costs at most
\[
     \ll j\exp\left(-2\epsilon\theta L+
                             O\left(\sum_{p\le y}p^{-1+2\theta}\right)\right).
\]
Take $U=\min(L/\log y,L/\log L)$ and
$\theta=\min(1/8,(\log U)/(4\log y))$. Then
$\theta L\gg U\log U$. The prime sum is
$O(1+\log\log y+\sqrt U\log U)$ since
$p^{2\theta}-1\le 2\theta\sqrt U\log p$.
The assertion follows from \eqref{eq:size}.
\end{proof}

Consequently the centered $\mathcal D_v$ counts have variance
$\ll j\Delta_v$ and the same limiting covariances after
normalization. In the following sections we use their Fourier
coefficients directly.

\section{Relations with no opposite pair}\label{sec:fractions}

For $j\ge1$ put $G_j(\alpha)=\min(j,1/\|\alpha\|_{\R/\Z})$
away from zero in $\R/\Z$, and $G_j(0)=0$.
Let $\mathcal F$ consist of all nonzero reduced fractions
modulo one of denominators dividing $P(b_*)$. Write $D(\alpha)$
for the reduced denominator. The next estimate is a form of
the argument of Montgomery and Soundararajan \cite[\S1]{MSPrimes}.
We include the details to obtain a bound for absolute values
before choosing the sieve coefficients.

\begin{lem}\label{lem:no}
Fix $k\ge3$. For some $c_k>0$ and $C_k>0$,
\begin{equation}\label{eq:no}
 \sum_{\substack{\alpha_1,\ldots,\alpha_k\in\mathcal F\\
                  \sum\alpha_i=0,\ \alpha_i+\alpha_l\ne0\ (i<l)}}
        \prod_{i=1}^k\frac{G_j(\alpha_i)}{\vph(D(\alpha_i))}
                  \ll_k j^{k/2-c_k}(\log(2h))^{C_k}.
\end{equation}
All relations are in $\R/\Z$.
\end{lem}

\begin{proof}
Fix $D_i=D(\alpha_i)$ and $M=[D_1,\ldots,D_k]$, the least
common multiple. Every prime of $M$ occurs at least twice.
For $I\subset\{1,\ldots,k\}$ with $|I|\ge2$ let $d_I$ be the
product of the primes occurring in just the $D_i$ for $i\in I$.
By the Chinese remainder theorem the relation is parametrized
by the independent groups
\begin{equation}\label{eq:local}
   x_{i,I}\in\tfrac1{d_I}\Z/\Z\quad(i\in I),\qquad
   \sum_{i\in I}x_{i,I}=0,\qquad
   \alpha_i=\sum_{I\ni i}x_{i,I}.
\end{equation}
Require that $\alpha_i$ have exact denominator $D_i$ by putting
this condition in its weight. Without these restrictions there
are $\prod D_i/M$ tuples. We use probability counting measure
on each group subject to its sum relation.

\subsect{The basic inequality}
For nonnegative functions $f_i$ of the coordinates incident to
$i$, the average of $\prod f_i$ in \eqref{eq:local} is at most
the product of the $L^2$ norms of the functions on their
individual groups. Indeed, at one $I$, fixing all other groups,
leave two coordinates in $I$ to the end and apply Cauchy's
inequality to their sum relation. The remaining $|I|-2$
coordinates are independent uniform variables, so one can
take $L^1$ on them, or $L^2$ as well. Repeat on the other
groups. This is the inequality of Montgomery and Vaughan
\cite[Lemma~1]{MVReduced}. The individual norms for $G_j$ satisfy
\begin{equation}\label{eq:grid}
    D^{-1}\sum_{a'=0}^{D-1}G_j(a'/D)^2\ll\min(D,j)
\end{equation}
by summing inverse squares beyond distance $1/j$.
After the coefficients in \eqref{eq:no}, the resulting bound
at fixed denominators is
\begin{equation}\label{eq:base}
            \ll_k j^{k/2}\frac1M\prod_i\frac{D_i}{\vph(D_i)} .
\end{equation}
Its sum is $\ll_k j^{k/2}(\log(2h))^{C_k}$ by Mertens'
estimates, since the ratios are each $\ll\log(2h)$ and
$\sum 1/M\le\prod_{p\le h^{b_*}}(1+2^k/p)$ over the possible
assignments. This proves the claim for bounded $j$.

Take $\delta=1/(1000 k^2)$ and $\tau_0=\delta/2^{k+2}$.
If $D_i<j^{1-\delta}$ for some $i$, \eqref{eq:grid} saves
$j^{\delta/2}$ at that index. The same holds for the terms
where $\|\alpha_i\|_{\R/\Z}>j^{-1+\delta}$, using the restricted
sum of squares in \eqref{eq:grid}. We can therefore assume
\begin{equation}\label{eq:near}
        D_i\ge j^{1-\delta},\qquad
        \|\alpha_i\|_{\R/\Z}\le j^{-1+\delta}\quad\text{for all }i.
\end{equation}

\subsect{Three or more indices}
At a group of size $d=d_I$ with $|I|\ge3$, take $L^1$ at
one index, before applying the remaining $L^2$ inequalities.
This replaces $\sqrt j$ there by
\begin{equation}\label{eq:gain}
                   O(\sqrt{j/d}+\log(2j)).
\end{equation}
Indeed on a translated grid of mesh $1/d$, apart from the
point closest to zero, the mean of $G_j$ is $O(\log(2j))$
by the bound $\min(j,1/\|\cdot\|_{\R/\Z})$. The square of
the exceptional contribution to the mean is at most $1/d$
times the mean square on the grid. Averaging over the
remaining coordinates now gives \eqref{eq:gain} by
\eqref{eq:grid}. This proves a power saving if any such
$d_I\ge j^{\tau_0}$. Otherwise the product of \emph{all}
these $d_I$ is at most $j^{\delta/4}$.

\subsect{Large denominators}
Call $d_{\{i,l\}}$ an edge between $i$ and $l$. Suppose
the edges incident to $i$ can be divided into two sets whose
products $E_1,E_2$ satisfy
\[
           E_1,E_2\ge j^{\tau_0},\qquad E_1E_2\ge j^{1+3\delta}.
\]
Fix all groups except these edges. The weight at $i$ is a
kernel on two translated grids of sizes $E_1,E_2$, since the
edges are pairwise coprime. Its operator norm for probability
measure is at most
\begin{equation}\label{eq:schur}
       \ll \sqrt{(j/E_1+\log(2j))(j/E_2+\log(2j))}
\end{equation}
by the row and column sums and the Schur test. Each neighbor
depends on a single edge at $i$, so the product of the other
weights separates into a function on each of the two grids,
times a constant. For each function its squared norm factors
into the individual squared norms by independence on the
edges. After \eqref{eq:schur} apply the basic inequality on
all remaining groups. Here \eqref{eq:schur} saves a power
compared with $\sqrt j$.

If $D_i>j^{1+4\delta}$, all edges below $j^{\tau_0}$ and
groups of three or more indices together contribute at most
$j^{\delta/4}$, by their number. Hence the preceding argument
applies if there are at least two edges of size $\ge j^{\tau_0}$
at $i$. Otherwise the unique large edge to a neighbor $l$
exceeds $j^{1+3\delta}$. If $l$ has a second large edge,
apply \eqref{eq:schur} at $l$. If it does not, the edge
cancels in $\alpha_i+\alpha_l$ and the remaining denominator
is at most $j^{2\delta}$. Its distance to an integer is
$\le 2j^{-1+\delta}$ by \eqref{eq:near}. For large $j$
this forces an opposite pair.

\subsect{Denominators close to the length}
There remains $j^{1-\delta}\le D_i\le j^{1+4\delta}$ for
every $i$. Some edge, say $d=d_{\{1,2\}}$, has size
$\ge j^{1/(2k)}$ by the lower bound for $D_1$ and the
bound on groups of three or more indices. Fix all other
$d_I$. Thus $D_i=d b_i$ for $i=1,2$ with $b_i$ fixed.
The signed numerators $a_i$ of $\alpha_i$ satisfy
$|a_i|\le j^{5\delta}$. The relation implies
\[
                    d\mid a_1 b_2+a_2 b_1
\]
since all other denominators are coprime to $d$.
The integer on the right is nonzero by the exclusion of
opposite pairs and has polynomial size in $j$. For any
numerators the divisor bound leaves $j^{o(1)}$ choices of
$d$. Thus in summing \eqref{eq:base} the factor $1/d$
costs in total $\ll j^{10\delta-1/(2k)+o(1)}$ for the
admissible edges, with only logarithmic losses on the other
groups. This is a power saving and proves the lemma.
\end{proof}

\section{Moments and increments of the short sieve}\label{sec:inc}

In the periodic model define
\[
  U_0(j,v)=\sqrt{\frac{\Delta_1}h}
          \sum_{0\le i<j}
                 \frac{\mathcal D_v(z+i)-\E_0\mathcal D_v(z+i)}
                      {\Delta_v}.
\]
Write $\Delta_j^k U_0(v)=U_0(k,v)-U_0(j,v)$ for an increment
in length, $0\le j<k\le h$.

\subsect{Coefficients}
At a frequency of denominator $D>1$ dividing $P(v)$, the
coefficient of $\mathcal D_v/\Delta_v$ is
\begin{equation}\label{eq:coef}
 c_D(v)=\frac{\mu(D)}{D\Delta_v}
       \sum_{\substack{m\mid P(v)\\(m,D)=1}}
                  \frac{\mu(m)}m\psi(\log(Dm)/L).
\end{equation}
Set it equal to zero if $D\nmid P(v)$. For $v\le w$ write
$\mathcal I=\{p\mid P(w)/P(v)\}$, with $p$ prime, and
$\lambda=\sum_{p\in\mathcal I}1/p$. Then
\begin{equation}\label{eq:newcoef}
   |c_D(v)|\ll\frac1{\vph(D)},\qquad
   |c_D(w)-c_D(v)|\ll
            \frac{\lambda+\ind_{\exists p\in\mathcal I,\ p\mid D}}
                 {\vph(D)} .
\end{equation}
Indeed Fourier inversion of $\psi$ leaves, apart from the
factor $\mu(D)/\vph(D)$ and a phase, the product of
\[
                \frac{1-p^{-1+i\xi/L}}{1-1/p}
                       \quad (p\mid P(v),\ p\nmid D).
\]
The sum of the absolute deviations from one is
$O(1+\log(2+|\xi|))$ by splitting at $\log p=L/(1+|\xi|)$.
The product over any subset is polynomially bounded in $\xi$.
The sum of deviations at primes of $\mathcal I$ is $O(\lambda)$.
Telescope at old denominators and use the first bound of
\eqref{eq:newcoef} at new ones.

\subsect{Gaussian moments}
For any fixed real linear combination $U$ of finitely many
$U_0(j,v)$, uniformly in the nodes, we have for fixed $m\ge1$
\begin{equation}\label{eq:gauss}
   \E_0 U^m=\mu_m(\E_0 U^2)^{m/2}+o(1),
\end{equation}
where $\mu_m$ is the $m$-th standard normal moment.
To see this, expand $U$ in nonzero frequencies with coefficients
$u_\alpha$. Then $u_{-\alpha}=\ov{u_\alpha}$ and
$\sum|u_\alpha|^2=O(1)$ by Lemma~\ref{lem:close} and
\eqref{eq:randomD}. Also
\[
 |u_\alpha|\ll \sqrt{\Delta_1/h}\,
                  G_h(\alpha)/\vph(D(\alpha))
                  \ll h^{-1/2}\log(2h),
\]
since $G_h(\alpha)\le D(\alpha)$.
Only zero sums of the frequencies survive. Remove a maximal
set of opposite pairs. If anything remains, there are at
least three remaining terms and Lemma~\ref{lem:no} gives $o(1)$
after normalization. Each removed pair costs $O(1)$ in absolute
sum. The full pairings yield the main term of \eqref{eq:gauss}.
Two different full pairings for the same tuple require a
frequency to occur twice up to sign among the pairs, costing
$O_m(\sum |u_\alpha|^4)=o(1)$. This also covers a frequency
of order two.

\begin{lem}\label{lem:rectangle}
There is $\eta_0>0$ depending only on the fixed threshold
interval such that, for $l=k-j$,
\begin{align}
  \E_0|\Delta_j^k U_0(a)|^4&\ll(l/h)^{1+\eta_0},\label{eq:edge}\\
  \E_0|\Delta_j^k U_0(w)-\Delta_j^k U_0(v)|^4
      &\ll(l/h)^{1+\eta_0}\lambda^{1+\eta_0}.
                                               \label{eq:rect}
\end{align}
\end{lem}

\begin{proof}
First omit the common factor $\sqrt{\Delta_1/h}$ from the
increments. The sum of squares of the Fourier coefficients
of the second increment is $\ll l\lambda/\Delta_1$. Indeed
use \eqref{eq:newcoef}, the bound $F_l(D)\le lD$, and
\[
     \sum_{D\mid P(w)}\frac D{\vph(D)^2}
       =\prod_{p\mid P(w)}(1+p/(p-1)^2)\ll1/\Delta_1 .
\]
Restricting this sum to $D$ divisible by at least one prime
of $\mathcal I$ gains a factor $O(\lambda)$. Also
$\lambda^2\ll\lambda$. For the first increment the same estimate
holds with $\lambda$ replaced by one. This proves sufficient
bounds for the paired contributions.

The terms with no opposite pair are bounded in either case by
$O(l^{2-c_4}(\log(2h))^{C})$ by Lemma~\ref{lem:no}.
This suffices for \eqref{eq:edge}. To keep the dependence on
$\lambda$ in \eqref{eq:rect} assume $\lambda>0$ and use also
\eqref{eq:base} with $j$ there replaced by $l$. If at least
two distinct primes of $\mathcal I$ occur in the least common
multiple, the sum of $1/M$ in that estimate gains
$O(\lambda^2)$ relative to its unrestricted product bound.
Indeed mark the supports of two such primes and sum $1/(pp')$.
If there is just one prime it gives $O(\lambda)$ and we gain
another $\lambda$ from \eqref{eq:newcoef} at any index not
containing it. If there are none we gain $\lambda^4$.
When the one prime occurs at all four indices, it lies in
$d_{\{1,2,3,4\}}$ and \eqref{eq:gain} saves a factor
$O(h^{-a/2}+l^{-1/2}\log(2l))$, since $p>h^a$.
Hence before normalization the unpaired terms are bounded by
a constant times
\begin{equation}\label{eq:two}
 l^2(\log(2h))^C
       \min\big(l^{-c_4},\,\lambda^2+\lambda(h^{-a/2}+l^{-1/2})\big).
\end{equation}

For clarity take $0<c\le\min(c_4,1/2)$ and use
$\min(l^{-c},\lambda^2)\le l^{-c/4}\lambda^{3/2}$.
Choose $0<\eta_0<1/4$ so small that
$b\eta_0<\min(a,1)/4$. After restoring the factor
$(\Delta_1/h)^2$, the term with $\lambda^{3/2}$ gives
\eqref{eq:rect} by $(l/h)^{1-\eta_0}l^{-c/4}\le h^{-c/4}$.
For the other two terms use $\lambda^{-\eta_0}\le h^{b\eta_0}$
and $(l/h)^{1-\eta_0}l^{-1/2}\le h^{-1/2}$.
There is room to absorb every fixed logarithmic power.
This proves both estimates.
\end{proof}

\section{Convergence of the arithmetic processes}\label{sec:limit}

Fix $m\ge4$ even. We may choose $0<\sigma<1/(4m)$ in
\eqref{eq:sieve}. Define an arithmetic process $U_X(j,v)$
like $U_0(j,v)$, using $b_{h^v}$ at the original arithmetic
positions of \eqref{eq:ap} or \eqref{eq:vertical}, and subtracting
the same constant per position as in the model,
\[
                 \overline b_v=\E_0\mathcal D_v(z).
\]
In a progression we may discard from $b_{h^v}$ all divisors
sharing a prime with $q$ because the positions are coprime to $q$.
Use the same interpolation as for $D_X$, writing the time
coordinate of $U_X(j,v)$ as $j/h$ when considering the process
on the rectangle.

\subsect{Arithmetic moments of the approximation}
For products of $k\le m$ values at arbitrary nodes the
difference between the expectations for $U_X$ and $U_0$ is
\begin{equation}\label{eq:transfer}
                        \ll X^{-1+k\sigma+o(1)}.
\end{equation}
Indeed, fix the $k$ positions and divisors. Divisibility at
all those positions specifies either no residue or one residue
modulo the least common multiple of the divisors. In a progression
write $r\equiv qz$ modulo that multiple. The density of the
class among the reduced residues modulo $q$ differs from its
model value by at most $O(2^{\omega(q)}/\vph(q))$ by
inclusion-exclusion, where $\omega(q)$ counts distinct prime
factors. In the interval problem take $z=\lfloor x\rfloor+1$.
The error per class is $O(1/X)$. There are at most
$X^{k\sigma}$ choices of the divisors. All other costs, including
$h^k$, the normalizations and powers of
$|\overline b_v|\ll1+L$, are $X^{o(1)}$. This proves
\eqref{eq:transfer}, also for fixed linear combinations and
increments with bounded coefficients.

We claim that for any fixed such $\sigma$,
\begin{equation}\label{eq:coupling}
                       \E\|D_X-U_X\|_\infty^2=o(1).
\end{equation}
Use \eqref{eq:max} first. In the progression problem the
difference of centers for $b_{h^v}$ is negligible uniformly
by the calculation for \eqref{eq:transfer} with $k=1$.
For intervals, in addition to the error in \eqref{eq:max}
we must bound
\[
   \frac{j}{N}\sum_{x<n\le x+N}
                         (b_{h^v}(n)-\overline b_v).
\]
Before the factor $j/N$ its second moment is
$\ll N\Delta_v+N^2 X^{-1+2\sigma+o(1)}$
by Lemma~\ref{lem:close}, \eqref{eq:randomD} and the same
two-divisor count with $N^2$ choices of positions.
Take $j=h$ in the bound and sum over at most $2+h^b$
threshold nodes. Since $h=X^{o(1)}$, the result is negligible
even after normalization. Bilinear interpolation preserves
the maximum bound on the grid, proving \eqref{eq:coupling}.

\subsect{Tightness}
Here use just $m=4$. Lemma~\ref{lem:rectangle} transfers
to $U_X$ by \eqref{eq:transfer}. A nonzero change of the prime
set has $\lambda\ge h^{-b}$ and $l/h\ge1/h$ for a nonempty
length increment, so the error is absorbed even for a single
cell. Use for the moment the vertical coordinate
\begin{equation}\label{eq:clockgrid}
           u_X(v)=\sum_{\substack{h^a<p\le h^v\\p\nmid q}}1/p
\end{equation}
at the nodes of the second grid. Equal coordinates correspond
to identical counts and normalizations. Interpolate on the
resulting grid, extending constantly above the last coordinate
to a common fixed endpoint $C>0$, possible by Mertens' estimates.
Call this process $\widetilde U_X(t,u)$.
By \eqref{eq:rect} the $L^4$ norm of any rectangular increment
is bounded by a constant times
\begin{equation}\label{eq:holder}
                  |\Delta t|^{(1+\eta_0)/4}
                  |\Delta u|^{(1+\eta_0)/4}.
\end{equation}
This holds first at nodes. For a fraction of a cell the
increment is linear in that fraction in each coordinate,
which is sufficient since $(1+\eta_0)/4<1$. A general
interval is a full grid interval and at most two partial
cells. Use the same argument for the lower edge with only
the first factor by \eqref{eq:edge}.

For detail, on a dyadic mesh of depths $r,s'$ on the two
axes, the $L^4$ norm of the largest absolute rectangular
increment over its cells is
$\ll 2^{-\eta_0(r+s')/4}$, by summing fourth powers.
On the lower edge the bound is $\ll 2^{-\eta_0 r/4}$.
Each interval on an axis is a disjoint union, up to endpoints,
of at most two dyadic intervals per depth, by taking maximal
ones. For dyadic endpoints first, expand any rectangular
increment on such a partition. The resulting bounds extend
to all endpoints by continuity. Since the process vanishes at
$t=0$, a value is the lower edge plus an anchored rectangular
increment. For a change within distance $2^{-d}$ in one
coordinate after rescaling the axes to unit length, only
depths at least $d$ are needed in that coordinate. Summation
gives both a uniform $L^4$ bound for the supremum and an
$O(2^{-\eta_0 d/4})$ bound in $L^4$ for the modulus of continuity
at that scale.

Interpolate \eqref{eq:clockgrid} linearly at the original nodes.
Under weak convergence of $\nu_X$ it converges uniformly to
$\int_a^v\dd\nu(u)/u$, since the step version does so by
monotonicity and the largest jump is at most $h^{-a}$.
Composing $\widetilde U_X$ with this interpolated coordinate
recovers precisely the prescribed interpolation of $U_X$.
Thus $U_X$ is tight and $\E\|U_X\|_\infty^4\ll1$.
The step and interpolated versions differ by $o(1)$ in
$L^4$ of the uniform distance, by the mesh $1/h$ in length
and jumps at most $h^{-a}$ in the other coordinate.
The same comparison in $L^2$ for $D_X$ follows from
\eqref{eq:coupling}, which holds for the step versions as
well by its grid proof.

\subsect{Finite-dimensional distributions}
Take any real linear combination of a fixed number of values.
We may use the step versions. By \eqref{eq:gauss},
\eqref{eq:transfer} and \eqref{eq:cov}, its moments for
$U_X$ through order $m$ tend to those of a centered normal
variable $G$ of the stated limiting variance.
For thresholds between nodes use that the step counts and
densities are constant up to the next available prime.
At fixed real frequency $\xi$, Taylor expansion of the
characteristic function to order $m-1$ gives for the
corresponding combination $Y$ of $D_X$,
\[
  \limsup_{X\to\infty}
      |\E\e^{i\xi Y}-\E\e^{i\xi G}|
                    \le 2|\xi|^m\E|G|^m/m!,
\]
using \eqref{eq:coupling} before expansion. The right side
tends to zero as $m$ tends to infinity through even integers.
The approximating sieve can change with $m$. No high moment
bound on the arithmetic error was used.

This proves convergence of finite-dimensional distributions.
Tightness proves convergence in the space of continuous functions.
The $L^4$ bound for the supremum of one approximation and
\eqref{eq:coupling} give convergence of the second moments
of the suprema, as well as of individual values. With
\eqref{eq:modelvar} this proves the conditional assertions
of Theorems~\ref{thm:main} and \ref{thm:general}.

\section{An unconditional range on every block}\label{sec:extensions}

Here one can work entirely with the block length as the scale of
the sieve. Thus even a starting point far beyond the block length
does not by itself restrict this version.

\begin{thm}\label{thm:local}
Suppose $\nu_X\to\nu$ and $h\to\infty$. Use the blocks of
Theorem~\ref{thm:short}. Set $L_0=\log B_0$ and $s_0=L_0/\log h$.
Suppose for some fixed $0<\kappa\le1$ that
\begin{equation}\label{eq:allblocks}
 s_0\to\infty,\qquad \log h=o(s_0\log s_0),\qquad
                   2^{\omega(q)}/\varrho\ll B_0^{1-\kappa}.
\end{equation}
Then the conclusions hold unconditionally and uniformly on
every block. One may use the original centers or $j\Delta_v$,
and may also center by the block mean.
\end{thm}

On taking the full domain as a single block we obtain all
the assertions of Theorems~\ref{thm:main} and \ref{thm:general}
under \eqref{eq:elementary} without assumptions on zeros.
Indeed $2^{\omega(q)}/\varrho=X^{o(1)}$. This also works for
any $B_0\ge X^\alpha$ with fixed $\alpha>0$. For prime $q$
and for the interval problem the last condition of
\eqref{eq:allblocks} holds with $\kappa=1$.

\begin{proof}
Use $L_0$ in place of $L$ in the definition of the short sieve,
the model and Lemma~\ref{lem:close}. The latter lemma applies
since $\log L_0=o(s_0\log s_0)$ by \eqref{eq:allblocks}.
In a progression, the count in a block of length $K$ in
a given residue class modulo $d$ coprime to $q$, restricted
to reduced representatives, is
$K\varrho/d+O(2^{\omega(q)})$. The same formula with $d=1$
counts all eligible representatives. Thus probabilities have
error $O(B_0^{-\kappa})$. In the interval problem the error is
$O(1/B_0)$. For moments up to order $m\ge4$ take
$\sigma<\kappa/(4m)$. Now the comparison \eqref{eq:transfer}
has error $B_0^{-\kappa+k\sigma+o(1)}$ on every block,
uniformly under translating the positions. All the arguments
for the short process apply, with the same limiting covariance.
It remains to justify the mean square replacement.
\subsect{An elementary majorant}
Fix $0<\epsilon<\sigma$
with $\psi=1$ on $[0,\epsilon]$ and put $Y=h^{b_*}$.
For any integer $n$ we have
\begin{equation}\label{eq:majorant}
 \max_{a\le v\le b}|e_{h^v}(n)|^2
  \ll_\psi
  \bigg(\sum_{\substack{d\mid(n,P_Y)\\d\le B_0^\sigma}}1\bigg)^2
    \sum_{\substack{d_0\mid(n,P_Y)\\
                  B_0^{\epsilon/2}<d_0\le B_0^\epsilon}}1 .
\end{equation}
Indeed, if $(n,P_Y)\le B_0^\epsilon$ all the errors vanish.
Otherwise multiply its prime factors until crossing
$B_0^{\epsilon/2}$, using $Y=B_0^{o(1)}$. This gives the last
divisor, while the first sum bounds both terms of the error
up to a constant.

Use \eqref{eq:majorant} at any position in either problem,
on any block of starting points. Its mean is bounded by
\begin{equation}\label{eq:tail}
   \ll B_0^{-\kappa+3\sigma+o(1)}
       + \exp(-\epsilon\theta L_0/2)
                       \prod_{p\le Y}(1+7p^{-1+\theta}).
\end{equation}
For each triple of divisors use the count just proved, with
zero contribution if a divisor shares a prime with the modulus
in a progression. For the main bound multiply by
$(d_0/B_0^{\epsilon/2})^\theta\ge1$ and sum without size
restrictions using the least common multiple. There are seven
nonempty supports at a prime. Take
\[
        U=\min(L_0/\log Y,L_0/\log L_0),\qquad
        \theta=\min(1/8,(\log U)/(4\log Y)).
\]
As in Lemma~\ref{lem:close} the product term with its exponential
is $\ll\exp(-c U\log U)$. Under \eqref{eq:allblocks},
$\log h=o(U\log U)$, so \eqref{eq:tail} saves every fixed
power of $h$. This estimate is uniform in the position, also
for all $N$ positions in \eqref{eq:vertical}.
By Cauchy's inequality it suffices to multiply it by $O(h^2)$
for the squared maximum of the partial sums and of the
correction with coefficient $j/N$. In the progression problem
it also bounds the mean correction after taking the global
average.

The part of the correction from $b_{h^v}-\overline b_v$ in
the interval problem is negligible on every block by the same
two-divisor count as in Section~\ref{sec:limit}, replacing
$X^{-1+2\sigma+o(1)}$ by $B_0^{-\kappa+2\sigma+o(1)}$.
Thus we have \eqref{eq:coupling} uniformly on all blocks.
Finally $|\overline b_v-\Delta_v|$ is bounded by a constant
times
\[
     \sum_{\substack{d\mid P_Y\\d>B_0^\epsilon}}1/d
       \le \exp(-\epsilon\theta L_0)\prod_{p\le Y}(1+p^{-1+\theta}),
\]
which again saves every fixed power of $h$. Thus the process
with deterministic center $j\Delta_v$ also satisfies
\eqref{eq:coupling}, by \eqref{eq:majorant} for its uncentered
sieve error. In particular the conditional mean of
the process tends uniformly to zero by the one-divisor count.
The rest of Section~\ref{sec:limit} now gives all the assertions.
\end{proof}

\section{How short can the sample be?}\label{sec:local}

We now prove Theorem~\ref{thm:short}. The important point is
that the block of starting points can be too short to apply
the divisor count in \eqref{eq:transfer} within it. We
average the square of a local moment instead. We need to
know how much spectral mass in the periodic model can lie in
a short arc, even after multiplication by an inverse of $q$.

\subsect{Spectral mass in an arc}
Choose an integer $H=X^{o(1)}$ with
\begin{equation}\label{eq:H}
                  h+1/\varrho=o(H),\qquad H=o(B_0).
\end{equation}
This is possible since $h+1/\varrho=X^{o(1)}$ and the ratio
$B_0/(h+1/\varrho)$ tends to infinity. For example, multiply
$h+1/\varrho$ by the lesser of $\log X$ and the square root
of this ratio, then round up.

Let $F$ be any fixed real linear combination of values of
$U_0$ as in \eqref{eq:gauss}, with coefficients $u_\alpha$
in its Fourier expansion. Put $\beta(\alpha)=\ov q\,\alpha$
in $\R/\Z$, where $\ov q$ is an inverse modulo $D(\alpha)$.
For intervals $\beta(\alpha)=\alpha$. Modulo one use the zero
class. When $P(b_*)=1$ the centered process is identically
zero. Define
\[
           \Sigma=\sum_\alpha |u_\alpha|^2\delta_{\beta(\alpha)}
                       \qquad\text{on }\R/\Z.
\]
Then $\Sigma(\R/\Z)\ll1$ and
\begin{equation}\label{eq:arc}
                  \sup_{|I|=1/H}\Sigma(I)=o(1).
\end{equation}
In fact put $w_D=D/\vph(D)^2$ for $D\mid P(b_*)$.
By \eqref{eq:newcoef} and \eqref{eq:grid}, all denominators
$D\le h^{1-\epsilon}$ together contribute at most
\[
       \ll \Delta_1\sum_{D\le h^{1-\epsilon}}w_D D/h
                   \ll h^{-\epsilon}.
\]
For $D>h^{1+\epsilon}$ the arc contains at most $1+D/H$
grid points even after the permutation. By $G_h\le h$,
their total contribution is at most
\[
         \ll\Delta_1 h\sum_{D>h^{1+\epsilon}} w_D(1/D+1/H)
                      \ll h^{-\epsilon}+h/H.
\]
For the remaining denominators use the bound
$O(\Delta_1 w_D)$ from \eqref{eq:grid}. Under the law on
$D\mid P(b_*)$ proportional to $w_D$, prime inclusion is
independent with probability
\[
                    \frac{p}{p^2-p+1}=\frac1p+O(1/p^2).
\]
Thus $\log D/\log h$ has limiting law $Z_{b_*}$ by the
calculation of Section~\ref{sec:periodic}. Since
$\Delta_1\sum w_D\ll1$ and this law has no atom at one, letting
$\epsilon$ decrease to zero proves \eqref{eq:arc}.

The covariance in the model for two starts at distance $d$
is
\[
              C(d)=\sum_\alpha |u_\alpha|^2 e(d\beta(\alpha)).
\]
It follows that
\begin{equation}\label{eq:Csmall}
                   \frac1H\sum_{d=1}^H |C(d)|^2=o(1).
\end{equation}
Indeed, insert the weights $1-|d|/(2H)$ on $|d|<2H$ to
majorize the sum up to a factor two. After division by $H$
the kernel of the double integral against $\Sigma$ is
$\ll(1+H\|u-u'\|_{\R/\Z})^{-2}$ by the Fej\'er formula.
Sum in arcs of length $1/H$ and use \eqref{eq:arc}.

\subsect{Two arithmetic starting points}
Use $r$ for a starting point in the full domain, for now
without the coprimality condition, and write $\E_*$ for its
uniform average. For progressions let
$W_q(r)=\ind_{(r,q)=1}/\varrho$, extended periodically,
and for intervals let $W_q=1$.
Let $F_X(r)$ be the same linear combination formed from
$U_X$, evaluated by the defining sums also for starts just
beyond the domain. Throughout this extension to arbitrary
starts we use only divisors coprime to $q$ in the short sieve.
It agrees with the original definition whenever $W_q$ is
nonzero. Fix an integer $k\ge1$. Choose
$\sigma<1/(16k)$ for the short sieve and set
$b_k=\E_0 F^k$. We claim
\begin{equation}\label{eq:window}
   \E_*\left|\frac1H\sum_{n=0}^{H-1}
         W_q(r+n)\big(F_X(r+n)^k-b_k\big)\right|^2=o(1).
\end{equation}
For $d=|n-m|>0$ the two-position version of
\eqref{eq:transfer} gives the mixed expectation in the
expanded square as
\begin{equation}\label{eq:twoaverage}
 R_q(d)\,\E_0\big[(F(z)^k-b_k)(F(z+\ov q d)^k-b_k)\big]
                 + O(X^{-1+2k\sigma+o(1)}),
\end{equation}
where $\ov q$ here can be taken modulo $P(b_*)$ and
\[
             R_q(d)=\prod_{p\mid q}
                   \frac{1-(2-\ind_{p\mid d})/p}{(1-1/p)^2}.
\]
To see this, assume $n\le m$ and use the simultaneous sieve
congruences on $r+n$ and $r+m$. Their least common multiple
is coprime to $q$. On the progression it suffices to set
$r+n\equiv qz$ modulo that multiple. The two coprimalities
exclude one or two residues at each prime of $q$.
Inclusion-exclusion costs at most $3^{\omega(q)}$ terms
with individual counting errors $O(1)$. After normalization
the main factor is $R_q(d)$ and the errors per choice are
$X^{-1+o(1)}$. In the interval problem the two integer starts
differ by $d$ and $R_1(d)=1$. This proves \eqref{eq:twoaverage}.

The bracketed average is $O_k(|C(d)|)+o(1)$ uniformly in $d$.
Indeed the proof of \eqref{eq:gauss} works for mixed moments
of $F(z)$ and $F(z+\ov q d)$ since translations just multiply
the coefficients by phases. Pairings internal to each set
cancel up to $o(1)$ upon centering. Every remaining pairing
has at least one cross covariance $C(d)$. For $d>0$,
\[
 R_q(d)\le d/\vph(d),\qquad
 \frac1H\sum_{d=1}^H (d/\vph(d))^2
       \le\prod_p\left(1+\frac{(1-1/p)^{-2}-1}p\right)\ll1.
\]
Thus Cauchy's inequality and \eqref{eq:Csmall} handle all
off-diagonal terms in \eqref{eq:window}. The diagonal costs
$O(1/(H\varrho))$ by the one-position transfer through order
$2k$ and $W_q^2=W_q/\varrho$. This proves the claim.
Also
\begin{equation}\label{eq:W}
          \E_*\left|\frac1H\sum_{n=0}^{H-1}W_q(r+n)-1\right|^2
                     \le\frac1{H\varrho}.
\end{equation}
For progressions apply the complete-period identity
\eqref{eq:randomD} with the primes of $q$. For intervals the
left side vanishes.

\subsect{From windows to the given blocks}
Write $I$ for a block, using counting measure for its length
in progressions and Lebesgue measure for intervals. In both
cases write $\int_I$ for the corresponding sum or integral.
The positive measure $W_q(r)\dd r$ on $I$ dominates the one
obtained by taking starts $r$ in $I$ with $r+H-1\in I$
and averaging their translates by $0,\ldots,H-1$, with the
weight at the translated point. Indeed each point occurs
with a coefficient between zero and one multiplying its
weight. By \eqref{eq:W} the mass of this smaller measure
divided by $|I|$ is $1+o(1)$ in mean absolute difference
over the blocks. Here the fraction lost in the lengths of
the integration domains is $O(H/B_0)$, and
$\sum |I|=X$ with the block lengths comparable.
The full measure has total mass $X$. Hence the discarded
positive measures have total mass $o(X)$, also when the
admissible starting points are sparse.

By \eqref{eq:window}, the integrals of $F_X^k-b_k$ for the
smaller measures, divided by $|I|$, tend to zero in mean
absolute value. The discarded measures contribute $o(1)$
in the same average by Cauchy's inequality and the bounded
global moment of order $2k$ for the short sieve. Thus
\begin{equation}\label{eq:blockmoment}
 \frac1{|I|}\int_I W_q=1+o(1),\qquad
 \frac1{|I|}\int_I W_q F_X^k=b_k+o(1)
\end{equation}
in mean absolute difference over the given blocks.
In particular a vanishing fraction are empty.

\subsect{Laws and second moments}
Denote the conditional probability on each nonempty block
by $\Prob_I$. In what follows convergence in probability over
blocks refers to drawing a block uniformly by number.
The first part of \eqref{eq:blockmoment} allows us to divide
by the actual mass on all but a vanishing fraction, and shows
that the average of conditional probabilities of any event,
weighted by $|I|/X$, differs from its global probability by
$o(1)$. Indeed the sum of absolute differences between these
weights and the actual masses $X^{-1}\int_I W_q$ is $o(1)$.
A uniform average by number is therefore bounded above by
a constant times the global probability plus $o(1)$, since
the lengths are comparable. Empty blocks can be assigned an
arbitrary law for this argument.
Use \eqref{eq:blockmoment} for each order up to an even $m$
with a common $\sigma<1/(16m)$. By \eqref{eq:coupling} and
Markov's inequality the conditional mean squared distance
from the actual process tends to zero in probability over
the blocks. This holds for the step versions as well.
Hence the Taylor argument in Section~\ref{sec:limit} gives
convergence in probability of the conditional characteristic
functions of any fixed finite vector to the target ones.

Here are details on passing to paths. For a finite vector
the conditional second moments are bounded in probability
by \eqref{eq:blockmoment} and \eqref{eq:coupling}. In fact
they converge by those equations. Thus convergence on a
countable dense set of frequencies suffices for conditional
weak convergence in probability, by the subsequence criterion
and the continuity theorem for characteristic functions.
For any bounded Lipschitz functional on the rectangle,
approximate the path by interpolation on a fixed fine mesh.
The expected error, averaged over the blocks, is arbitrarily
small in the limit by global tightness and the mass assertion
of \eqref{eq:blockmoment}. The same approximation works for
the limiting process. This gives convergence in probability
for each bounded Lipschitz functional, hence for a metric
of weak convergence using a countable convergence-determining
class on this separable space.

Finally the global uniform integrability of the squared
supremum bounds the conditional tail in probability. Indeed
outside blocks of mass below $|I|/2$, the mean of the
conditional tail is bounded by a constant times the global
tail. Truncation now proves convergence in probability for
second moments, including those of the uniform norm and the
squared distance to the step version. It also shows that
$\|\E_I D_X\|_\infty$ tends to zero in probability over
blocks. First take a fixed mesh and then use the global modulus
of continuity in mean, by tightness and uniform integrability.
For step functions use the conditional mean square comparison
with the interpolants.
This proves the assertion with the extra centering.
For simultaneous second moments at every threshold one
may use the same mesh argument on the squared values, with
tail truncation. Taking tolerances tending to zero sufficiently
slowly for the metric and the moment errors gives a single
exceptional fraction tending to zero, as claimed.

\subsect{Why both conditions occur}
If $B_0\varrho$ stays bounded, a positive fraction of the
blocks are empty or have only a bounded number of admissible
points, by counting. Laws with a bounded number of atoms
cannot converge weakly to a nondegenerate normal law.
This issue can arise independently of \eqref{eq:omission}:
take $q$ to be the product of the primes between $h^{b_*}$
and a sufficiently large $w$, using Mertens' estimates to
make $\varrho$ as small as desired.

For the other condition, take the interval problem with
$h=\lfloor\exp(L^{1/3})\rfloor$. Use the deterministic center
from Section~\ref{sec:extensions}. Fix $v$ and write $V(x)$
for the normalized count at time one, so that $\tau(v)>0$.
If all blocks have length $\le Ch$ and comparable lengths,
the conditional conclusions with the original center cannot
hold outside a vanishing fraction. Otherwise the squared
block means would average to $o(1)$ by uniform integrability
of the squared values. This holds also with deterministic
center by the global mean square comparison with
\eqref{eq:vertical}.
For a fixed positive integer $M$ consider
\[
                U_M(x)=\frac1{Mh}\int_0^{Mh} V(x+w)\dd w
\]
on $[X,2X-Mh]$. Replacing $V$ by the block means gives
mean square $o(1)$ by Jensen's inequality. The difference
integrates to zero on every complete block. The two boundary
pieces are contained in intervals of length $Ch$ at the ends
of the window. By Cauchy's inequality on these intervals
and integration in $x$, they contribute $O(C^2/M^2)$ to the
mean square, with constant independent of $M$.

On the other hand, Theorem~\ref{thm:main} at length $(M+1)h$
with the \emph{same} threshold shows that the limiting second
moment of $U_M$ is
\begin{equation}\label{eq:obstruction}
   \frac{\tau(v)}{M^2}\int_0^M\int_0^M(1-|u-u'|)_+\dd u\dd u'
              =\tau(v)\left(\frac1M-\frac1{3M^2}\right).
\end{equation}
Indeed, we may use the deterministic center at both lengths
by Theorem~\ref{thm:local} on the full domain. Use the threshold
coordinate $v\log h/\log((M+1)h)$,
enlarging the fixed coordinate interval if necessary.
The two normalizations differ by a factor tending to
$\sqrt{M+1}$ since $\Delta_1$ changes by a ratio tending
to one. The increment from $x+w$ to $x+w+h$ is the difference
of two prefix counts, up to bounded endpoint errors on
replacing $w$ by $\lfloor w\rfloor$. This gives the average
of unit increments of Brownian motion on $[0,M+1]$ with
variance rate $\tau(v)$. The second moments pass by the
uniform integrability already proved, which also allows us
to discard the last $Mh$ starting points. Equation
\eqref{eq:obstruction} contradicts the preceding bound for
large fixed $M$.

The same obstruction occurs for prime moduli. Take integer
$h\to\infty$ and a prime $q\equiv1\bmod P_{h^{b_*}}$ as large
as necessary, by Dirichlet's theorem. All the sifted counts
at the chosen threshold now equal counts on consecutive
integers with the same starts. Condition \eqref{eq:elementary}
holds, and the argument with sums instead of integrals gives
\eqref{eq:obstruction} again. The omitted representative $q$
is harmless, since one can restrict the windows to
$1\le r\le q-1-Mh$. This establishes the two limitations
claimed in the introduction.

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with the
research, writing, bibliography and internal reviews.
These are proposed proofs. No part is claimed to have been
verified and understood by a human. The supplementary file
\texttt{Sifting.lean} checks finite algebraic identities for
the two-position kernel, the random-divisor variance formula
and several related bounds in Lean 4.35.0 with Mathlib at \texttt{56a005855ea1}.
The supplementary Python script checks examples by exact
enumeration. Neither check verifies the analytic estimates
or the convergence in law.

\end{document}